\documentclass[a4paper,11pt]{article}
\usepackage[a4paper,margin=26mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem}
\usepackage{cite}
\usepackage{authblk}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={A proof of Bermond's conjecture on long cycles},
 pdfsubject={Graph theory},pdfkeywords={circumference, degree sum, long cycle}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=4pt}
\date{}
\begin{document}
	\title{A proof of Bermond's conjecture on long cycles
		\thanks{Leilei Zhang's work was supported by the National Natural Science Foundation of China (Grant Nos. 12601664, 12571365), JSPS KAKENHI (Grant No.~25KF0036), the Hubei Provincial Natural Science Foundation of China (Grant No.~2025AFB309), the China Postdoctoral Science Foundation (Grant No.~2025M773113), and the Fundamental Research Funds for the Central Universities, Central China Normal University (Grant No.~CCNU24XJ026).}}

	\author[1, 2]{Leilei Zhang\footnote{Email: \texttt{mathdzhang@163.com}}}

\affil[1]{\footnotesize School of Mathematics and Statistics, Key Laboratory of Nonlinear Analysis \& Applications (Ministry of Education), Central China Normal University, Wuhan 430079, China}
\affil[2]{\small Faculty of Environment and Information Sciences, Yokohama National University, Yokohama, Japan}

\maketitle

\vspace{-2.71828em}
\begin{abstract}
Let $G$ be a $2$-connected graph with vertices $x_1,\ldots,x_n$, and
let $c$ be an integer with $1\le c\le n$. Bermond conjectured that $G$ contains a cycle of length at
least $c$ if $d(x_i)+d(x_j)\ge c$ for every nonadjacent pair $x_i,x_j$
such that $i<j$, $i+j\ge c$, $d(x_i)\le i$ and $d(x_j)<j$.
Li and Ning proved this conjecture for $n\ge 3c-1$. We prove it for all
$n$ and $c$. A key step is a bound on the number of intervals formed
by the neighbours of one end of a path.

\end{abstract}

\section{Introduction}
\subsection{Degree conditions for long cycles}

All graphs in this paper are finite and simple. The \emph{circumference}
$c(G)$ of a graph $G$ is the length of a longest cycle in $G$. We use
$N(v)$ for the set of neighbours of $v$, $d(v)=|N(v)|$ for its
degree and $\delta(G)$ for the minimum degree of $G$.

Let $G$ be a $2$-connected graph of order $n$. In 1952, Dirac~\cite{Dirac}
proved that $c(G)\ge\min\{n,2\delta(G)\}$. Bermond~\cite{Bermond} and Linial~\cite{Linial}
proved the following degree sum version. If $c$ is a positive integer
with $c\le n$ and $d(u)+d(v)\ge c$ for every pair of nonadjacent
vertices $u,v$, then $c(G)\ge c$. When $c=n$, this is Ore's theorem~\cite{Ore}
on Hamilton cycles.

How can one reduce the number of pairs to be checked?
For Hamilton cycles, Las Vergnas~\cite{LV} showed that one can use
an ordering $x_1,\ldots,x_n$ of the vertices. It suffices to check
the nonadjacent pairs $x_i,x_j$ with $i<j$, $i+j\ge n$,
$d(x_i)\le i$ and $d(x_j)<j$. In 1976, Bermond~\cite{Bermond}
proposed replacing $n$ by $c$ in both the index sum and the degree
sum. His conjecture was listed by Bollob\'as~\cite[Conjecture~32,
p.~296]{Bollobas} and later discussed by Dean and Fraisse~\cite{DF}
and Li and Ning~\cite[Conjecture~2]{LN}.

In this paper we prove Bermond's conjecture. To distinguish the
index of a vertex $v$ from its position on a path, we denote its
index by $\lambda(v)$.

\begin{theorem}\label{main}
Let $G$ be a $2$-connected graph of order $n$, let $c$ be an integer
with $1\le c\le n$, and let $\lambda:V(G)\to\{1,\ldots,n\}$ be a
bijection. Suppose that for any two nonadjacent vertices $u,v$ with
$\lambda(u)<\lambda(v)$,
\begin{equation}\tag{B}\label{B}
 d(u)\le\lambda(u),\quad d(v)<\lambda(v),\quad
 \lambda(u)+\lambda(v)\ge c
 \quad\Longrightarrow\quad d(u)+d(v)\ge c .
\end{equation}
Then $c(G)\ge c$.
\end{theorem}

For comparison, consider the ordering $d(x_1)\le\cdots\le d(x_n)$.
P\'osa~\cite[Theorem~3]{Posa} proved that if $2\le k\le n/2$ and
$d(x_i)>i$ for $1\le i<k$, then $c(G)\ge 2k$. This is a special
case of Theorem~\ref{main}. Indeed, if $i<j$ and $d(x_i)\le i$,
then $i\ge k$, so $d(x_j)\ge d(x_i)\ge d(x_{k-1})\ge k$.
For the same ordering, Bondy~\cite[Theorem~1]{Bondy} proved that
$c(G)\ge c$ if $d(x_i)+d(x_j)\ge c$ whenever $i<j$, $d(x_i)\le i$
and $d(x_j)\le j$. This condition also implies \eqref{B}.

For an arbitrary ordering and $c<n$, Dean and Fraisse~\cite{DF}
proved that $c(G)\ge c$ under a related condition. For each
nonadjacent pair $x_i,x_j$ with
$i<j$, $d(x_i)\le i$ and $d(x_j)<j$, they required a degree sum of
at least $c$ if $i+j\ge n$, and at least $\min\{j+1,c\}$ if $i+j<n$.
This condition also restricts pairs with $i+j<c$. On the other hand,
when $c\le i+j<n$ and $j+1<c$, the required sum is smaller than $c$.

A different approach to Bermond's conjecture is to count vertices
of large degree. In their proof of a conjecture of Woodall~\cite{Woodall},
Li and Ning~\cite[Theorem~1.2]{LN} showed that if at least $n/2+k$
vertices have degree at least $k$, then $c(G)\ge 2k$.
For $k=\lceil c/2\rceil$, they showed that under \eqref{B} at most
$c-1$ vertices have degree less than $k$. Since $n-c+1\ge n/2+k$
when $n\ge 2c+2k-2$, they obtained Bermond's conjecture for
$n\ge 3c-1$~\cite[Theorem~2.2]{LN}. The same calculation covers
$n=3c-2$ when $c$ is even.

Recently, He, Li and Yang~\cite[Theorem~1.1]{HLY} proved a conjecture
of H\"aggkvist and Jackson~\cite{HJ}. They proved that
$c(G)\ge\min\{n,2k\}$ whenever at least
$\max\{2k-1,(n+k+2)/2\}$ vertices have degree at least $k$.
Together with the count of Li and Ning, this implies Bermond's
conjecture for $n\ge 2c+\lceil c/2\rceil$. Indeed, for
$k=\lceil c/2\rceil$ and $n\ge 2c+k$ we have
\[
 n-c+1\ge c+k+1\ge 2k-1
 \quad\text{and}\quad
 2(n-c+1)-(n+k+2)=n-2c-k\ge 0 .
\]
The proof below works for all orders and does not use either bound
on the number of vertices of large degree.

\subsection{Outline of the proof}

Fix $n$ and $c$, and suppose that $G$ is a counterexample with as
many edges as possible.
The ends of each nonedge are then joined by a path on at least $c$
vertices. On such a path, keep one end fixed and rotate the other end.
Each possible new end is nonadjacent to the fixed end. Thus, if we
can find enough possible ends of bounded degree, we can use their
largest label to apply \eqref{B}.

We first show that the vertices of large degree or large label form
a clique. The key observation is that a rotation preserves the path
edges between neighbours of the fixed end. Lemma~\ref{runs} bounds
the number of intervals formed by these neighbours. We next choose a
path on exactly $c$ vertices. At one end $b$ we assign $d(b)$ distinct
vertices of label at most $\lambda(b)$ to the neighbours of $b$.
The main difficulty is that a count from the other end may use
some of these vertices again. We resolve this by changing the
assignments one interval at a time. A matching ensures that the
vertices chosen outside the path are distinct.

\section{A lemma on the ends of a path}

For a path $P$, let $|P|=|V(P)|$. For a vertex $v$ and a set $X$
of vertices, let $N_P(v)=N(v)\cap V(P)$, $d_P(v)=|N_P(v)|$ and
$N_P(X)=\bigcup_{v\in X}N_P(v)$. For a cycle $C$, define
$N_C(v)=N(v)\cap V(C)$. Orient $P$ from its first vertex
to its last vertex. If $u$ precedes $v$, then $u\vec P v$ and
$v\overleftarrow P u$ denote the same subpath in opposite directions.
We allow a subpath to have just one vertex. The predecessor and
successor of $v$ are denoted by $v^-$ and $v^+$ when they exist.
For $X\subseteq V(P)$, the sets $X^-$ and $X^+$ consist of the
predecessors and successors of vertices of $X$, respectively.
An \emph{interval} of $X$ on $P$ is a maximal nonempty sequence of
consecutive vertices of $P$ belonging to $X$.

We shall use the following result of Kopylov~\cite{Kopylov}
(see also \cite[Theorem~4.3]{FKLV}). If $P$ is a path from $y$ to
$w$ in a $2$-connected graph $G$, then
$c(G)\ge\min\{|P|,d_P(y)+d_P(w)\}$. In particular, if
$c(G)<c\le |P|$, then
\begin{equation}\label{kop}
                  d_P(y)+d_P(w)\le c-1.
\end{equation}
For $|P|>c$ we shall need a bound that also takes the positions
of the neighbours of $y$ into account. For related arguments using
crossing pairs, see Ma and Yuan~\cite[Section~3]{MY}.

\begin{lemma}\label{runs}
Let $c,s$ be positive integers and let $G$ be a $2$-connected graph
with $c(G)<c$. Let $P$ be a path from $y$ to $w$ with $|P|=c+s$. If $N_P(y)$ has $t$
intervals on $P$, then
\begin{equation}\label{run}
                 d_P(y)+d_P(w)+t\le c+1 .
\end{equation}
List the vertices of $N_P(y)\cup N_P(w)$ in their order on $P$.
Let $\beta$ be the number of consecutive pairs $(v,u)$ in this list
with $v\in N_P(w)$ and $u\in N_P(y)$. If $\beta\ge1$, the right sides
of \eqref{kop} and \eqref{run} can be reduced by $(\beta-1)s$ and
$(\beta-1)(s-1)$, respectively.
\end{lemma}

\begin{proof}
Let $M=N_P(y)$. Since $|P|\ge c$, we have $yw\notin E(G)$. Each
interval of $M$ contributes just one vertex of $M^-\setminus M$,
namely the predecessor of its first vertex. Hence
$|M\cup M^-|=|M|+t$.

Suppose first that $\beta\ge1$. For any $v\in N_P(w)$ preceding
$u\in M$, the cycle $y\vec P v\,w\overleftarrow P u\,y$ has length
at most $c-1$. Thus at least $s+1$ vertices lie strictly between
$v$ and $u$. In particular,
\[
 M^-\cap N_P(w)=\varnothing,\qquad
 (M\cup M^-)\cap N_P(w)^+=\varnothing .
\]
Indeed, an intersection in the first equality would leave no vertex
between $v$ and $u$, and one in the second would leave at most one.

For each of the $\beta$ pairs, none of the vertices strictly between
$v$ and $u$ lies in $M\cup N_P(w)$. Only $u^-$ can lie in $M^-$,
and only $v^+$ can lie in $N_P(w)^+$. These open intervals are
pairwise disjoint. Since $w$ also lies outside $M^-\cup N_P(w)$,
we obtain
\[
 \begin{aligned}
 |M|+d_P(w)&\le c+s-1-\beta s=c-1-(\beta-1)s,\\
 |M|+t+d_P(w)&\le c+s-\beta(s-1)=c+1-(\beta-1)(s-1).
 \end{aligned}
\]

Now suppose that $\beta=0$. Let $a$ be the last neighbour of $y$
on $P$ and $f$ the first neighbour of $w$. If $f$ preceded $a$,
the first member of $M$ after $f$ and its predecessor in the list
would yield a counted pair. Thus $a$ precedes $f$ or $a=f$.

We need two vertex-disjoint paths from $y\vec P a$ to $f\vec P w$
whose interiors avoid both subpaths and whose ends include $a$ and
$f$. If $a=f$, take the one-vertex path at $a$ and a shortest path
from $y\vec P a^-$ to $f^+\vec P w$ in $G-a$. If $a\ne f$, contract
$y\vec P a^-$ and $f^+\vec P w$ to single vertices $y'$ and $w'$,
respectively. No single vertex separates $\{y',a\}$ from $\{f,w'\}$.
Indeed, deleting $y'$ or $w'$ leaves $a\vec P f$, and deleting any
other vertex leaves a contraction of a connected graph. By Menger's
theorem~\cite{Menger} there are two disjoint paths between the two
sets. Since both sets have size two, each contracted vertex is an end.
For each contracted vertex, use the original end of its incident
path edge in the corresponding subpath. This recovers the required
paths in $G$.

Let $u$ and $v$ be the other ends on $y\vec P a$ and $f\vec P w$,
respectively. Let $z$ be the first member of $M$ after $u$ and
$z'$ the last member of $N_P(w)$ before $v$. They exist since
$a\in M$ and $f\in N_P(w)$. The path $u\overleftarrow P y\,z\vec P a$
contains all of $M\cup M^-$ except possibly $z^-$, since there is
no member of $M$ strictly between $u$ and $z$. Similarly,
$f\vec P z'\,w\overleftarrow P v$ contains $w$ and all of $N_P(w)$.
The two connecting paths join these subpaths into a cycle. Only
when $a=f$ have we counted a vertex twice. Consequently,
\[
 c-1\ge c(G)\ge (|M|+t-1)+(d_P(w)+1)-1 ,
\]
so in this case $|M|+d_P(w)+t\le c$.
\end{proof}

\section{Proof of Theorem~\ref{main}}

Suppose that $G$ satisfies \eqref{B} and $c(G)<c$. Since every
$2$-connected graph contains a cycle, we have $c\ge4$. Adding edges
preserves \eqref{B}. Indeed, if a remaining nonedge satisfies the
three conditions on the left after an edge is added, it satisfied
them before, and its degree sum has not decreased. We may therefore
assume that adding any missing edge creates a cycle of length at
least $c$. We call a path or a cycle \emph{long} if it has at least
$c$ vertices.

For any nonedge $yx$, deleting the new edge $yx$ from a long cycle
in $G+yx$ leaves a long path $P$ from $y$ to $x$ in $G$. Conversely,
the ends of any long path in $G$ are nonadjacent and have no common
neighbour outside the path, since either would yield a long cycle.
It follows from \eqref{kop} that
\begin{equation}\label{non}
 d(y)+d(x)\le c-1+n-|P|\le n-1
 \qquad\text{for every nonedge }yx.
\end{equation}

Since $G$ is not Hamiltonian, the theorem of Las Vergnas~\cite{LV,DF}
provides a nonedge whose labels sum to at least $n$ and whose ends
satisfy the two degree restrictions in \eqref{B}. By \eqref{B} their
degree sum is at least $c$. Hence, by \eqref{kop}, one end of a long
path joining them has a neighbour outside the path. Extending the path
at that end, we see that $G$ has a path on more than $c$ vertices.
In particular $r=n-c\ge1$. Let $q=\lfloor(c-1)/2\rfloor$. We call a
vertex \emph{high} if its degree is greater than $q$.

\subsection{A clique in the maximal graph}

Let $P$ be any long path from $y$ to $x$. Denote
$L_P=N_P(y)^-$ and $R_P=N_P(x)^+$. For $u\in L_P$, the edge $yu^+$ allows us to replace $P$ by
$u\overleftarrow P y\,u^+\vec P x$.
We call this operation a \emph{rotation} at $y$. It includes the
case $u=y$, which leaves $P$ unchanged. A rotation or an extension
by one edge at $y$ thus yields $d(y)$ possible first vertices,
namely the vertices of $L_P$ and the neighbours of $y$ outside $P$.
We call these the candidates at $y$. Each is nonadjacent to $x$.
The candidates at $x$ are defined in the same way using $R_P$.

If $|P|>c$, the two sets of candidates are disjoint. In fact, the
only possible common vertices lie in $L_P\cap R_P$, and for such
a vertex $u$ the cycle $y\vec P u^-\,x\overleftarrow P u^+\,y$
has length $|P|-1\ge c$.

Let $p$ be the least positive integer for which at least $p$ vertices
have degree at most $p$. Since $G$ is $2$-connected, $p\ge2$. We
shall prove that $Q$ is a clique, where
\[
 Y=\{v:d(v)\ge c-p\},\qquad
 Q=Y\cup\{v:\lambda(v)\ge c-p\}.
\]
Suppose that $v\in Q$ is nonadjacent to every vertex of a nonempty
set $X\subseteq V(G)\setminus\{v\}$. For $D=\max_{u\in X}d(u)$,
we first prove that
\begin{equation}\label{index}
 D\le |X|\quad\Longrightarrow\quad d(v)+D\ge c .
\end{equation}
Suppose to the contrary that $D\le|X|$ and $d(v)+D<c$. By the
definition of $p$, we have $D\ge p$. Hence $v\notin Y$ and
$\lambda(v)\ge c-p\ge c-D>d(v)$. Choose $u\in X$ of largest label.
Then $\lambda(u)\ge |X|\ge D\ge d(u)$. If $\lambda(u)>\lambda(v)$,
the label $\lambda(v)$ is missing from $X$, so $\lambda(u)\ge |X|+1>d(u)$.
In both orders of the labels, \eqref{B} yields $d(v)+d(u)\ge c$,
a contradiction.

It follows that \emph{every long path starting at a vertex of $Q$
omits a neighbour of that vertex}. To see this, take a longest
path from the same vertex $v$ containing all vertices of the given
path. Let $S$ be its vertex set and $X$ the set of all possible
last vertices of paths from $v$ on $S$. By maximality every neighbour
of every vertex of $X$ belongs to $S$. By rotating at a last vertex
of maximum degree $D$ in $X$, we obtain $D$ members of $X$.
By \eqref{index} and \eqref{kop}, respectively,
$d(v)+D\ge c$ and $|N(v)\cap S|+D\le c-1$. A neighbour of $v$ outside $S$ is also
outside the original path.

Let $k=|Q|$. Among all longest paths in $G$, first maximize the
degree of the first vertex. Then fix this vertex and maximize the
degree of the last vertex. For either end of degree $d$, all its $d$ candidates
have degree at most $d$. Hence both end degrees are at least $p$.
Since no end of a longest path has a neighbour outside it, no candidate
belongs to $Q$. The path has order greater than $c$, so its two sets
of candidates are disjoint. Consequently $2p\le n-k$. In particular,
$k<n$ and hence $c-p>1$. There are $r+p+1$ labels from $c-p$ to $n$,
so $2p\le n-k\le c-p-1$ and $3p\le c-1$.

We next show that $|Y|\ge r+1$. Among $p$ vertices of
degree at most $p$, some vertex $z$ has $\lambda(z)\ge p$. If
$\lambda(z)<c-p$, then at least $(r+p+1)-p=r+1$ vertices of label
at least $c-p$ are nonadjacent to $z$. Each has degree at least
$c-p$, since otherwise \eqref{B} would force a degree sum of at
least $c$ with $z$. If $\lambda(z)\ge c-p$, consider instead the
$r+p+1$ vertices other than $z$ with label at least $c-p-1$. Again
at least $r+1$ are nonadjacent to $z$. Since $3p\le c-1$,
$d(z)<\lambda(z)$ and $(c-p)+(c-p-1)\ge c$. A vertex of degree
below $c-p$ meets its degree restriction even at label $c-p-1$,
as this label is smaller than $\lambda(z)$. Thus \eqref{B} again
places all these nonneighbours in $Y$.

We now bound the number $t$ of intervals of $N_P(y)$ on a long path
$P$ from $y$ to $x$. For either end $v$, let
$f_v=|N(v)\setminus V(P)|$. We claim that if $|P|>c$ or $f_x>0$, then
\begin{equation}\label{marks}
 t\le c+1-d(y)+f_y-p,\qquad
 t\le 1+f_y\le r\quad\text{if }y\in Q .
\end{equation}
Keep $y$ fixed and allow rotations and extensions at the other end.
Among the paths obtained choose one of maximum order, say $P'$,
and then maximize the degree of its last vertex $z$. Since $|P|>c$
or $f_x>0$, we have $|P'|\ge c+1$. All neighbours of $z$ lie on
$P'$. Its $d(z)$ candidates have degree at most $d(z)$, so $d(z)\ge p$.
If $y\in Q$, then $d(z)\ge c-d(y)$ by \eqref{index} applied to
these candidates.

In each operation the old and new last vertices are nonadjacent to
$y$. Thus the neighbours of $y$ on the path do not change, and no
edge between two of them is added or deleted from the path. Since an
interval of $j$ vertices contains $j-1$ path edges, the number $t$
does not change either. By \eqref{run} on $P'$,
$t\le c+1-(d(y)-f_y)-d(z)$. The two lower bounds on $d(z)$ give
\eqref{marks}, since $f_y\le n-|P'|\le r-1$.

We next count the vertices outside $Q$. Let $P$ be a long path
from $y\in Q$ to $x$. Assume that no longer path from a vertex of
$Q$ to $x$ contains $V(P)$, and that $x$ has no neighbour in $Q$
outside $P$. We claim that
\begin{equation}\label{count}
       n-k\ge d(x)-|R_P\cap Q|+f_y+|L_P\cap Q|-1 .
\end{equation}
First count the $d(x)-|R_P\cap Q|$ candidates at $x$ outside $Q$.
For each $b\in L_P\cap Q$, we can rotate to a path from $b$ to $x$
on $V(P)$. Hence $b$ has a neighbour outside $P$. All such neighbours
lie outside $Q$ by maximality, and none is adjacent to $x$, since
otherwise we obtain a long cycle. We can therefore count all $f_y$
neighbours of $y$ outside $P$ in addition to the candidates at $x$.

It remains to count one more vertex for each $b\in (L_P\cap Q)
\setminus\{y\}$. Consider these vertices in their order on $P$. If
$b$ shares no neighbour outside $P$ with an earlier member of
$L_P\cap Q$, choose any neighbour of $b$ outside $P$. Otherwise,
let $a$ be such an earlier member and let $w$ be a common neighbour
outside $P$. If $a^+=b$, then
$b\,w\,a\overleftarrow P y\,b^+\vec P x$ contradicts maximality.
If $a^+\ne b$, consider the path
\[
              b^-\overleftarrow P a^+\,y\vec P a\,w\,b\vec P x .
\]
It contains $V(P)\cup\{w\}$, so $b^-\notin Q$. Also $b^-\notin R_P$.
Indeed, if $b^-\ne a^+$, then $b^{--}$ is the second vertex of this
path. An edge $b^{--}x$ would close a cycle on all but its first
vertex, of length $|P|\ge c$. If $b^-=a^+$, then $b^{--}=a$ is a
candidate at $y$ and is nonadjacent to $x$. We can thus choose $b^-$.
These predecessors are distinct, lie on $P$ and were not counted
at $x$. This proves \eqref{count}.

We are ready to prove that $Q$ is a clique. Otherwise there is a
long path with both ends in $Q$. Let $\ell$ be the largest order
of such a path. We first prove that both ends of every such path
of order $\ell$ are high. Each end starts a path of order greater
than $\ell$, since we can extend at the other end. Among all vertices
of $Q$ starting paths of order greater than $\ell$, choose $v$ of
minimum degree. Take a longest path from $v$ and, on its vertex set,
choose the last vertex $x$ of maximum degree. As in the proof following
\eqref{index}, all neighbours of $x$ are on the path and
$d(v)+d(x)\ge c$.

Now take a longest path from $Q$ to $x$ containing this vertex set.
Its first vertex has degree at least $d(v)$ by the choice of $v$.
The two sets of candidates are disjoint and together have size at
least $c$. Since $|Y|\ge r+1$ and $n=c+r$, at least one
candidate lies in $Y$. No candidate at $x$ belongs to $Q$, by the
choice of $\ell$. No candidate outside the path at the first end
belongs to $Q$, by maximality. Thus we can rotate to a first vertex
$y\in Y$. Denote the resulting path by $P$. The vertex $x$ still
has all its neighbours on $P$, and $f_y\ge1$. By \eqref{count}
and then by counting all candidates outside $Q$, we have
\[
 n-k\ge d(x)+|L_P\cap Q|,\qquad
 n-k\ge d(y)+d(x)-|L_P\cap Q| .
\]
Since $d(y)\ge c-p$ and $n-k\le c-p-1$, addition yields
$2d(x)\le2(n-k)-(c-p)\le c-p-2$. Thus $d(v)\ge c-d(x)>q$,
as desired.

We next show that some path of order $\ell$ with both ends in $Q$
has an end in $Y$. Take a path $P$ of order $\ell$ with both ends
in $Q$. If $\ell>c$, the two high ends have at least $2(q+1)\ge c$
distinct candidates. One lies in $Y$ and must be on $P$ by the
choice of $\ell$. A rotation suffices. Suppose now that $\ell=c$
and no path of order $\ell$ with both ends in $Q$ has an end in $Y$. By maximality of $G$,
each vertex of $Y$ is adjacent to every other vertex of $Q$, since
a nonedge would yield the required path. Hence all of $Y$ lies on
our path, as an omitted vertex of $Y$ would join its ends to form a
long cycle. Denote the first end by $y$. The other end has a neighbour
outside the path, so \eqref{marks} applies. All members of $Y$ are
neighbours of $y$, and at most $r$ of them can be last in an interval
of $N_P(y)$. Since $|Y|\ge r+1$, some member of $Y$ precedes another
neighbour of $y$ and can replace $y$, a contradiction.

Orient the chosen path $P$ from $y\in Y$ to $x\in Q$. Neither
end has a neighbour in $Q$ outside $P$. On reversing $P$, the sets
$L_P$ and $R_P$ exchange roles. Applying \eqref{count} in both
directions and using $f_y+f_x\ge d(y)+d(x)-c+1$ from \eqref{kop},
we obtain
\[
 2(n-k)\ge d(y)+d(x)+f_y+f_x-2\ge 2d(y)+2d(x)-c-1 .
\]
Since $n-k\le c-p-1$ and $d(y)\ge c-p$, this yields $2d(x)\le c-1$,
contrary to $x$ being high. Thus $Q$ is a clique.

We finish this part by proving that
\begin{equation}\label{clique}
      x\text{ nonadjacent to some vertex of }Q
             \quad\Longrightarrow\quad d(x)\le c-k .
\end{equation}
Choose a longest path $P$ from $Q$ to $x$, with first vertex $y$.
It is long by maximality of $G$ and contains $Q$, since any omitted
member of the clique could be added before $y$. Every vertex in
$R_P$ is nonadjacent to $y$, so $R_P\cap Q=\varnothing$. If $|P|=c$
and $f_x=0$, then $d(x)=|R_P|\le c-k$. Otherwise \eqref{marks}
applies. Of the $k-1$ vertices of $Q\setminus\{y\}$, all belong
to $N_P(y)$ and at most $1+f_y$ are last in their intervals. Since
$y\in L_P$, we have $|L_P\cap Q|\ge k-1-f_y$. By \eqref{count},
$n-k\ge d(x)+k-2$. As $k\ge r+p+1$, we obtain
$d(x)\le n-2k+2\le c-k$.

In particular, every high vertex is adjacent to every vertex of
$Y$ other than itself. Indeed, if $x$ is nonadjacent to a member
of $Y$, then $d(x)\le n-1-(c-p)=r+p-1$ by \eqref{non}.
Together with \eqref{clique} this yields
$2d(x)\le(c-k)+(r+p-1)<c$.

\subsection{The choice of a path on \texorpdfstring{$c$}{c} vertices}

We first describe how to count rotations when one end must stay in a
prescribed set $H$. Fix $x$ and let $S$ be the vertex set of a longest
path from $H$ to $x$, with $|S|\ge c$. Here and below, a path from
$H$ to $x$ may have internal vertices in $H$. Consider a nonempty
family of such paths on $S$ that is closed under rotations keeping
$x$ fixed and the first vertex in $H$. Let
\[
 F=\{u\in S\cap H:N(u)\subseteq S\},\qquad
 U=V(G)\setminus(H\cup N[x]),
\]
where $N[x]=N(x)\cup\{x\}$. For each path count, over all its edges
with both ends in $H$, the number of ends in $F$. Thus an edge inside
$F$ contributes two. Let $J$ consist of the first vertices of paths
for which this count is minimum in the family.

For every minimizing path $P$ from $y$ to $x$, we claim that
\begin{equation}\label{assign}
 d(y)\le |U|+|J|,\qquad
 y\notin F\quad\Longrightarrow\quad |N(y)\cap H|\le |U|.
\end{equation}
We prove both bounds by assigning distinct vertices to the neighbours
of $y$. We shall also use the assignments themselves.

For $a\in L_P\cap H$, rotation to $a$ replaces $aa^+$ by $ya^+$.
If $a^+\notin H$, neither edge is counted. If $a^+\in H$, the
contribution of $a^+$ is unchanged. In this latter case the count increases by one
if $y\in F$ and $a\notin F$, decreases by one if $y\notin F$ and
$a\in F$, and stays the same otherwise. We also need the following fact.
Suppose $a$ precedes $a'$ on $P$ and both $a^+$ and $(a')^+$ belong
to $N(y)\cap H$. If $a$ and $a'$ have a common neighbour $w$ outside
$S$, then
\[
             a^+\vec P a'\,w\,a\overleftarrow P y\,(a')^+\vec P x
\]
is a path from $H$ to $x$ on $S\cup\{w\}$, contrary to maximality.
The same path works when $a=y$ or $a^+=a'$.

For each $a^+\in N_P(y)$, assign $a$ to $a^+$ if $a\in U\cup J$.
Since $a$ is nonadjacent to $x$, the only remaining case is
$a\in H\setminus J$. Then the rotation to $a$ strictly increases the
count. By the change computed above, $y\in F$, $a\notin F$ and
$a^+\in H$. Assign to $a^+$ any neighbour of $a$ outside $S$.
It cannot be in $H$, since it would extend the rotated path. It is
nonadjacent to $x$, since it would otherwise close a long cycle.
Thus it lies in $U$. The preceding fact shows that all these choices
are distinct. If $y\in F$, this accounts for all neighbours of $y$.
If $y\notin F$, no rotation increases the count, so no vertex outside
$S$ has been used. Each neighbour of $y$ outside $S$ lies in $U$ by
the same extension and cycle arguments, and we assign it to itself.
This proves the first bound in \eqref{assign}.

For the second bound suppose $y\notin F$. By maximality,
$N(y)\cap H\subseteq S$. For each $a^+\in N(y)\cap H$ with
$a\notin H$, use $a\in U$. If $a\in H$, then $a\notin F$, since
otherwise rotation to $a$ would decrease the count. In this case
use a neighbour of $a$ outside $S$. As above, these choices are in
$U$ and are distinct. This proves \eqref{assign}.

We now specify the path needed for the rest of the proof. Let
\[
 B=\{v:d(v)\le q<\lambda(v)\},\quad
 A=B\cup\{v:d(v)>q\},\quad L=V(G)\setminus A .
\]
For two vertices in $B$, both degrees are below the corresponding
labels, the label sum is at least $2(q+1)\ge c$, and the degree
sum is at most $2q<c$. Hence $B$ is a clique by \eqref{B}.
Since $3p\le c-1$, we have $c-p>q$ and thus $Q\subseteq A$.
All labels in $L$ are at most $q$, so $|L|\le q$.

\medskip\noindent
\emph{We claim that there is a path $P_0$ on $c$ vertices from $b$
to $x$ with the following properties, where $a=\lambda(b)$ and
$m=c-d(b)$.}
\begin{enumerate}
\item $a>\max\{d(b),q+1\}$, $N(b)\subseteq V(P_0)$ and $d(x)\ge m$.
\item For each $u\in L_{P_0}$ with $\lambda(u)>a$, one can choose a
neighbour $w_u$ outside $P_0$ with $\lambda(w_u)\le a$ so that all
the chosen vertices are distinct.
\item Every path from $b$ on more than $c$ vertices ends at a vertex
of degree less than $m$.
\end{enumerate}

Suppose, until the end of this subsection, that no such path exists.
We apply \eqref{assign} with $H\supseteq A$ and with the family of
all paths on $S$ from $H$ to the fixed vertex $x$.

We first consider the case in which the vertex $y$ of largest label
in $U\cup J$ belongs to $J$, is high and satisfies $d(y)+d(x)\ge c$.
We shall prove that we can choose $z$ with
\begin{equation}\label{high}
 z\in J\setminus F,\qquad d(z)\ge d(y),\qquad
 |S|>c\ \Longrightarrow\ z\in Y .
\end{equation}
If $J\cap Y\ne\varnothing$, choose $z=y$ when $y\in Y$ and any
$z\in J\cap Y$ otherwise. In either case $d(z)\ge d(y)$ and
$z\notin F$, since every long path starting in $Q$ omits a neighbour
of its first vertex.

Suppose that $J\cap Y=\varnothing$ and let $P$ be a minimizing
path starting at $y$. Since $y$ is high and $Y\subseteq H$, any
vertex of $Y$ outside $S$ would extend $P$ at $y$. Thus $Y\subseteq S$.
If $y\notin F$, no rotation to a vertex of $H$ increases the count.
Since $P$ minimizes the count, each such rotation also attains the
minimum. Thus $L_P\cap H\subseteq J$ and $L_P\cap Y=\varnothing$.
Every member of $R_P$ is nonadjacent to $y$, so $R_P$ also avoids
$Y$. If $|S|>c$, the candidate sets are disjoint and
$d(y)+d(x)\le n-|Y|<c$, a contradiction. Hence $|S|=c$, and $z=y$
proves \eqref{high}.

It remains to rule out $y\in F$. Let $m=c-d(y)\le d(x)$. Since
$N(y)\subseteq S$, we have $y\notin Q$. As $y$ has largest label
in $J$ and $J\cap Y=\varnothing$, it follows that $J\cap Q=\varnothing$.

We first prove $m\ge r+p$. Otherwise $d(y)=c-m>c-k$, so by
\eqref{clique} all $k$ vertices of $Q$ are neighbours of $y$ on $P$.
If $|S|=c$, then $d(y)+d(x)\ge c$ and \eqref{kop} imply that $x$
has a neighbour outside $S$. Thus in either case \eqref{marks}
applies with $f_y=0$. At most $m-p+1\le r$ neighbours of $y$ are
last in their intervals. Consequently,
\[
 |L_P\cap Q|\ge k-(m-p+1),\qquad L_P\cap Y\ne\varnothing ,
\]
where the second assertion uses $|Y|\ge r+1$. Since $J$ avoids $Q$,
each vertex of $L_P\cap Q$ lies in $H\setminus J$ and has a
neighbour outside $S$. The proof of \eqref{assign} shows that these
outside neighbourhoods are pairwise disjoint and avoid $N(x)$.
Rotate to $u\in L_P\cap Y$. By \eqref{kop} on this path, $u$ and
$x$ together have at least
$(c-p)+m-(c-1)=m-p+1$ distinct neighbours outside $S$. Counting
one further neighbour for every other member of $L_P\cap Q$ yields
\[
 r\ge n-|S|\ge m-p+1+|L_P\cap Q|-1\ge k-1\ge r+p,
\]
a contradiction.

Now $m\ge r+p$. By \eqref{non}, each vertex of degree at least
$m$ is adjacent to all members of $Y$ other than itself. The same
is true of $y$, since it is high. On any long path from $y$ to a
vertex of degree at least $m$, both ends are therefore outside $Y$,
all of $Y$ lies on the path, and neither set of candidates meets $Y$.
Indeed, an end in $Y$ or an omitted member of $Y$ would close a long
cycle, and each candidate is nonadjacent to the opposite end.
Since the end degrees sum to at least $c>n-|Y|$, the two sets
cannot be disjoint. Thus every such path has order exactly $c$.
This proves (iii) for $b=y$ and shows that $|S|=c$.

To verify (i) and (ii), observe that all $d(y)$ vertices in the
first assignment of \eqref{assign} have labels at most $\lambda(y)$.
In particular, $\lambda(y)\ge d(y)\ge q+1$, and every vertex of
$L_P$ of larger label was replaced by a distinct neighbour outside
$S$. This proves (ii). By \eqref{kop}, $x$ has a neighbour $w$
outside $S$. Since $P$ extends to $w$, (iii) implies $d(w)<m\le q+1$.
If $\lambda(w)>\lambda(y)$, then $d(w)<\lambda(w)$ and
$\lambda(w)+\lambda(y)\ge c$. Since $w$ is nonadjacent to $y$,
we would have $d(w)\ge m$ by \eqref{B}. Thus $\lambda(w)\le\lambda(y)$.
No assigned vertex is adjacent to $x$, so $w$ was not assigned.
Hence $\lambda(y)\ge d(y)+1>q+1$. This proves (i), contradicting
our supposition and completing the proof of \eqref{high}.

We next derive the form of \eqref{high} used when $x$ has small
degree. Suppose $d(x)\le\min\{q,\lambda(x)\}$ and each possible first
vertex has degree at least $c-\lambda(x)$ and greater than all labels
in $U$. We claim that we can choose $z$ with
\begin{equation}\label{low}
 z\in J\setminus F,\qquad d(z)\ge c-d(x),\qquad
 |S|>c\ \Longrightarrow\ z\in Y .
\end{equation}
By the first bound in \eqref{assign}, the largest label in $U\cup J$
is at least the degree of each vertex in $J$. It must therefore
belong to some $y\in J$, and $\lambda(y)\ge d(y)\ge c-\lambda(x)$.
If $\lambda(y)>\lambda(x)$, then $\lambda(y)>d(y)$ because $x$ is
absent from $U\cup J$. If $\lambda(y)<\lambda(x)$, then
$2\lambda(x)>\lambda(x)+\lambda(y)\ge c$, so $\lambda(x)>q\ge d(x)$.
In both cases $d(y)+d(x)\ge c$ by \eqref{B}. Since $d(x)\le q$,
$y$ is high. Applying \eqref{high} proves \eqref{low}.

As a first consequence, $A$ is not a clique. Otherwise $L\ne\varnothing$
since $G$ is not complete. Choose $x$ of largest label in $L$.
Since $|A|\ge n-q\ge q+2$ and $d(x)\le q$, it is nonadjacent to
some vertex of $A$. As this vertex has degree at least $|A|-1$, by \eqref{non}
we have $d(x)\le n-|A|=|L|\le\lambda(x)$. Take $H=A$
and a longest path from $A$ to $x$. It is long, and every possible
first vertex has degree at least
$|A|-1\ge\max\{q+1,c-\lambda(x)\}$, since $n\ge c+1$.
All labels in $U\subseteq L$ are at most $q$. For a vertex $z\in J\setminus F$ as in \eqref{low},
we now have $|A|-1=|N(z)\cap A|\le |U|\le q$ by \eqref{assign},
a contradiction.

We next bound the degree of the last vertex of a path starting in
$B$. For any path $P$ from $b\in B$ to $u$, we claim that
\begin{equation}\label{long}
             |P|>c\quad\Longrightarrow\quad d(u)<c-\lambda(b).
\end{equation}
Suppose otherwise and choose a counterexample to \eqref{long} with
$\lambda(b)$ largest. Let $s=c-\lambda(b)$ and
$H=\{v:\max\{d(v),\lambda(v)\}\ge s\}$. Since $\lambda(b)\ge q+1$,
we have $s\le q+1$ and $A\subseteq H$. If $v\in H\setminus\{b\}$
has degree less than $s$, then $\lambda(v)\ge s>d(v)$.
Both labels exceed the respective degrees, the labels sum to at
least $c$ and the degrees sum to less than $c$. Hence $vb\in E(G)$
by \eqref{B}.

Take $x=b$ and a longest path from $H$ to $b$. Its order exceeds
$c$ by our choice of $b$. Every possible first vertex is nonadjacent
to $b$, so has degree at least $s$. All labels in $U$ are less
than $s$. By \eqref{low} we can choose a minimizing path $P$
from some $u\in Y\setminus F$ to $b$. As $P$ omits a neighbour of
$u$, we have $r\ge2$. Since $Q\subseteq H$ is a clique containing
$u$, by \eqref{assign} we have
\[
 r+p\le k-1\le |N(u)\cap H|\le |U|<s .
\]
Here $U$ is nonempty, and the last inequality follows by counting
its labels.

Let $R=H\setminus N[u]$. Since $b\in H$ and the ends of $P$ are
nonadjacent, $b\in R$. As $d(u)\ge c-p$, every member of $R$ has
degree at most $n-1-(c-p)=r+p-1<s$ by \eqref{non}. Therefore each
member of $R\setminus\{b\}$ is adjacent to $b$. Let $t$ be the number of intervals of
$R\cap V(P)$ on $P$. One ends at $b$. For each of the other $t-1$
intervals, let $v$ be the vertex immediately following it. Since
$v^-b\in E(G)$, the paths
\[
 u\vec P v^-\,b\overleftarrow P v
 \quad\text{and}\quad
 u\vec P v^-\,b\overleftarrow P v^+
\]
have orders $|P|$ and $|P|-1$, respectively. Both are long, so
neither $v$ nor $v^+$ is adjacent to $u$. Since $v\notin R$ and
$v\ne u$, we have $v\notin H$. Moreover, $v$ is not used in the
second assignment of \eqref{assign}. Indeed, the only vertices of
$P$ used there are predecessors of neighbours of $u$ in $H$.
The $t-1$ vertices just found are distinct. Since all vertices
outside $H$ have labels less than $s$, it follows that
\[
              |N(u)\cap H|\le n-|H|-(t-1)\le s-t .
\]

All $n-\lambda(b)=r+s$ vertices of label greater than $\lambda(b)$
belong to $H$. We claim that each such vertex $z$ in $R$ starts an
interval of $R$ on $P$. Since $d(z)<s\le q+1$, we have $z\in B$
and $zb\in E(G)$. If $z$ were outside $P$, we could extend $P$
at $b$ to $z$. If $z$ were on $P$ with $z^-\in R$, we could use
$u\vec P z^-\,b\overleftarrow P z$. In either case, on reversing
the path we would contradict the choice of $b$, since
$d(u)\ge s>c-\lambda(z)$. This proves the claim. Counting $u$,
its neighbours in $H$ and the first vertices of the $t$ intervals
gives $r+s\le 1+(s-t)+t=s+1$, contrary to $r\ge2$.
This proves \eqref{long}.

It follows that every long path with both ends in $A$ has order
exactly $c$. Indeed, both ends cannot be in $B$, since $B$ is a clique.
If one end is $b\in B$ and the other is high, use \eqref{long} and
$c-\lambda(b)\le q+1$. If both ends are high, they are adjacent to
all members of $Y$ other than themselves. As in the proof of
\eqref{high}, the two sets of candidates avoid $Y$, while the sum of
their sizes is at least $c>n-|Y|$. Hence the path cannot have more
than $c$ vertices.

We can now choose the two ends together. Since $A$ is not a clique,
there is a long path with both ends in $A$. Let $S$ be its vertex
set, so $|S|=c$. With $H=A$ and $F=\{u\in A\cap S:N(u)\subseteq S\}$,
minimize the same count as in \eqref{assign} over all paths on $S$
with both ends in $A$. Among the minimizing paths choose one with
as few ends in $F$ as possible. Call every path satisfying both
choices optimal.

Fix either end of an optimal path as $x$. The path is longest
from $A$ to $x$, and the other end belongs to $J$ as defined in
\eqref{assign}, since the count is independent of the orientation.
If this other end belongs to $F$, then $J\subseteq F$, since a
replacement outside $F$ would reduce the number of ends in $F$.
In all cases a replacement in $J\setminus F$, when available,
preserves optimality.

Suppose that no optimal path has an end in $F$. Applying the second
bound of \eqref{assign} in both directions to the ends $x,y$ of any
optimal path, we obtain
\[
 |N(x)\cap A|\le |L\setminus N(y)|,\qquad
 |N(y)\cap A|\le |L\setminus N(x)|.
\]
On adding the numbers of neighbours in $L$, we obtain
$d(x)+d(y)\le 2|L|<c$.
Thus one end, say $x$, lies in $B$. Whenever the fixed end is in
$B$, every possible first vertex in $A$ is high, since $B$ is a
clique. Its degree is at least $q+1\ge c-\lambda(x)$ and all labels
in $U$ are at most $q$. Hence \eqref{low} yields an optimal path
whose end degrees sum to at least $c$, a contradiction.

Choose $b$ of largest label among the ends in $F$ of optimal paths.
Fix its opposite end $x$. Then $J\subseteq F$, and every member
of $J$ is an end of an optimal path. If $b$ is high, then by
\eqref{assign}, $|U|+|J|\ge d(b)>q$. Since all labels in $U$ are at
most $q$, $b$ has largest label in $U\cup J$. If $x$ is high, then
$d(b)+d(x)\ge c$ and \eqref{high} contradicts $J\subseteq F$.
If $x\in B$, then \eqref{low} also contradicts $J\subseteq F$.

It follows that $b\in B$. Fix $b$ and apply \eqref{low} to choose
an optimal opposite end $x\notin F$ with $d(x)\ge c-d(b)$. Orient
this path $P_0$ from $b$ to $x$ and let $a=\lambda(b)$. With $x$
fixed, $J\subseteq F$ and every label in $U\cup J$ is at most $a$.
Thus the first assignment of \eqref{assign} proves (ii). The $d(b)$
assigned vertices are nonadjacent to $x$. All vertices of $N(x)\cap L$
also have label at most $a$, so $d(b)+|N(x)\cap L|\le a$.
Since $d(x)\ge c-d(b)$, applying the second bound of
\eqref{assign} with $b$ fixed yields
\[
 c-a\le d(x)-(a-d(b))\le |N(x)\cap A|
       \le |L\setminus N(b)|\le q .
\]
In particular $a+q\ge c$. If a vertex of $L\setminus N(b)$ had
label $q$, then \eqref{B} would force its degree sum with $b$ to
be at least $c$, although both degrees are at most $q$. Thus
$|L\setminus N(b)|\le q-1$, and $a\ge c-q+1\ge q+2$. Since
$b\in F\cap B$, this proves (i). Finally, $d(b)<a$ and
\eqref{long} imply (iii). This contradiction proves the existence
of $P_0$.

\subsection{Counting from the two ends}

Fix $P_0,b,x,a,m$ satisfying (i)--(iii), and let $S=V(P_0)$ and
$W=V(G)\setminus S$. We first bound the set of possible last vertices
of paths from $b$ on more than $c$ vertices. Let $L_0$ be the largest
subset of $V(G)\setminus N[b]$ such that every $u\in L_0$ satisfies
$d(u)<m$ and $d(u)\le |L_0|$. This set exists, since a union of sets
with these properties still has both properties.

Let $X$ consist of the last vertices of all paths from $b$ on more
than $c$ vertices. Since $N(b)\subseteq S$ and $d(b)+d(x)\ge c$, by \eqref{kop}
we have $d_{P_0}(x)<d(x)$. Thus $x$ has a neighbour in $W$ and
$X\ne\varnothing$.
Every $u\in X$ is nonadjacent to $b$ and has degree less than $m$
by (iii). Since all $d(u)$ candidates at $u$ belong to $X$,
we have $d(u)\le |X|$. Consequently $X\subseteq L_0$.

We claim that
\begin{equation}\label{small}
      |L_0|<c-a\le q,\qquad \lambda(u)\le a\quad (u\in L_0).
\end{equation}
The bound $c-a\le q$ follows from (i). If $|L_0|\ge c-a$, choose
$u\in L_0$ of largest label. Then $\lambda(u)\ge |L_0|\ge d(u)$
and $\lambda(u)+a\ge c$. If $\lambda(u)>a$, then
$\lambda(u)>|L_0|$, since the label $a$ is absent from $L_0$.
As $d(b)<a$, we have $d(u)\ge c-d(b)=m$ by \eqref{B} in either
order, a contradiction. Thus $|L_0|<c-a$. Now a vertex
$u\in L_0$ of label greater than $a$ would have
$d(u)\le |L_0|<q<a<\lambda(u)$ and $\lambda(u)+a\ge c$, again
contradicting \eqref{B}.

Let $H=V(G)\setminus L_0$. Starting with $P_0$, keep $b$ fixed and
rotate the other end, requiring it to remain in $H$. Since $d(x)\ge m$,
the initial end $x$ belongs to $H$. Since $X\subseteq L_0$, each
resulting path is a longest path from $b$ to $H$. Read these paths
in reverse and apply \eqref{assign} to this family, which is closed
under the required rotations. Here $U=L_0$. Some $z\in J$ has
$d(z)\ge m$. Otherwise each $z\in J$ would be nonadjacent to $b$,
with $d(z)<m$ and $d(z)\le |L_0|+|J|$ by \eqref{assign}. Since
$\varnothing\ne J\subseteq H$, the set $L_0\cup J$ would contradict
the choice of $L_0$.

Orient a corresponding minimizing path $P$ from $b$ to $z$.
Since $d(b)+d(z)\ge c$ and $N(b)\subseteq S$, by \eqref{kop}
we have $d_P(z)<d(z)$. Thus $z\notin F$. The second assignment
in \eqref{assign} maps $N(z)\cap H$ injectively into $L_0$.
In the present orientation, a neighbour $u\in H$ of $z$ is assigned
$u^+$ if $u^+\notin H$, and a neighbour of $u^+$ outside $S$
otherwise. Denote the image by $M$. Since $M$ and $N(z)\cap L_0$
are subsets of $L_0$,
\begin{equation}\label{overlap}
 d(z)=|M|+|N(z)\cap L_0|\le |L_0|+|M\cap N(z)|.
\end{equation}
It remains to find $d(b)$ distinct vertices of label at most $a$
outside $M\cap N(z)$. Indeed, by \eqref{small} all members of this
intersection also have labels at most $a$, so this will imply
$d(b)+|M\cap N(z)|\le a$.

In what follows $U$ denotes $N(b)$. On $P_0$, assign to each
$p\in L_{P_0}$ the vertex $p$ if $\lambda(p)\le a$, and the vertex
$w_p\in W$ from (ii) otherwise. These $d(b)$ vertices are distinct.
In passing from $P_0$ to $P$, each rotation deletes an edge incident
with the new last vertex and adds one incident with the old last
vertex. Neither last vertex belongs to $N[b]$. Thus the intervals
of $U$ are unchanged as vertex sets, although some may be reversed.

Suppose there are $t$ such intervals. Keep the assignment for $b$
and those for the tails of the directed edges of $P_0$ inside $U$.
This accounts for $1+(|U|-t)=d(b)-t+1$ vertices. We shall first
replace any of these vertices lying in $M\cap N(z)$. We shall then
choose one more vertex for each of the $t-1$ nonempty segments
between consecutive intervals of $U$ on $P$. We call these segments
\emph{gaps}. Unless indicated otherwise, predecessors and successors
now refer to $P$.

For $p\in S\setminus\{z\}$ we shall use the following observation.
If $p$ and $z$ have a common neighbour $w$ in $W$, then the path
$b\vec P p\,w\,z\overleftarrow P p^+$ has $c+1$ vertices. Hence
\begin{equation}\label{succ}
          N(p)\cap N(z)\cap W\ne\varnothing
                    \quad\Longrightarrow\quad p^+\in X\subseteq L_0 .
\end{equation}
The vertices in $N[b]$ lie outside $M$. Thus only a kept vertex
$w_p$ can belong to $M\cap N(z)$. For such a vertex, \eqref{succ}
shows that $p$ ends its interval of $U$ on $P$. Since $p$ was the
tail of an edge inside $U$ on $P_0$, this interval has at least
two vertices, so $p^-\in U$. Also $p^+\in L_0$ and $z\in H$,
so $p^{++}$ exists. If $p^{++}\in U$, then
$b\vec P p\,w_p\,z\overleftarrow P p^{++}\,b$ is a cycle of
length $c$. Hence $p^{++}\notin U$.

We show that $p^+$ is nonadjacent to $z$. Since $w_p\in M\cap W$,
by the definition of $M$ there are consecutive vertices
$h^-,h\in H$ such that $h^-z,hw_p\in E(G)$. A rotation at $z$ makes $h$ the last
vertex. Thus $h$ is nonadjacent to $b$, so $h\ne p$. Also $h\ne p^+$
since $p^+\in L_0$. If $h$ precedes $p$, then
\[
          b\vec P h^-\,z\overleftarrow P p\,w_p\,h\vec P p^-\,b
\]
is a cycle containing $S\cup\{w_p\}$. If $h$ follows $p$ and
$p^+z\in E(G)$, then
\[
          b\vec P p\,w_p\,h\vec P z\,p^+\vec P h^-
\]
is a path on $c+1$ vertices ending in $H$, contrary to $X\subseteq L_0$.
This also covers $h=z$. We can therefore replace $w_p$ by $p^+$.
All the replacements are distinct, have label at most $a$ by
\eqref{small}, and lie outside $N[b]$. None immediately precedes
a vertex of $U$.

Consider a gap of $P$ with vertex set $I$. Let $v\in U$ immediately
follow it.
If possible, choose a vertex of $I$ of label at most $a$ that is
nonadjacent to $z$ and has not been used as a replacement. Otherwise
we shall either use an assignment from $P_0$ or find a cycle $C$
containing $bv$ and a path $T$ disjoint from $C$. In the latter
case $\varnothing\ne V(T)\subseteq I$, all labels on $T$ will
exceed $a$ and its first vertex will be adjacent to $v$. In the last construction below, we choose $v$ on the path just
before the rotation that first formed the gap.

First suppose that $I$ has a vertex of label at most $a$, and let
$d$ be the last one. The last vertex of $I$ is nonadjacent to $z$,
since otherwise $b\vec P v^-\,z\overleftarrow P v\,b$ is a cycle
of length $c$. This vertex precedes $v\in U$, so it was not used as
a replacement. Thus $d\ne v^-$. Let $T=v^-\overleftarrow P d^+$.
By the choice of $d$, all vertices of $T$ have labels greater than
$a$. If $d$ is adjacent to $z$, use the cycle
$C=b\vec P d\,z\overleftarrow P v\,b$. Otherwise $d=p^+$ replaced
$w_p$ above, and we use $C=b\vec P p\,w_p\,z\overleftarrow P v\,b$.
In the first case $C$ and $T$ cover $S$. In the second case they
cover $(S\setminus\{d\})\cup\{w_p\}$.

Now suppose that all labels in $I$ exceed $a$. If $I$ was also a
gap on $P_0$ as a vertex set, its last vertex $p$ on $P_0$ belongs
to $L_{P_0}$ and has an assigned vertex $w_p$. On $P$, the successor
of $p$ lies in $I\cup U\subseteq H$ by \eqref{small}. Thus $w_p$
is nonadjacent to $z$ by \eqref{succ}, and we choose $w_p$ for $I$.
It was not among the kept assignments, since $p\notin U$ and $p\ne b$.

Otherwise consider the first rotation that made $I$ a gap as a
vertex set. On the path just before this rotation, let $v$ be the
last vertex of $U$. Let $u$ be the vertex joined to the old last vertex in this
rotation. The edge deleted is the one from $u$ to its old successor.
The vertex $u$ must precede $v$, since a rotation at or after $v$
changes no gap. If the two vertices of $U$ bounding the new gap
were in the same piece after the deletion, $I$ would already have
been a gap, possibly in reverse order. Thus the new edge lies
inside $I$ or forms its left boundary. In either case $I$ contains
the whole old segment after $v$, now in reverse order. Let $T$ be
this segment in its old order. Since $|U|=d(b)\ge2$, the old
subpath from $b$ to $v$ closes with $vb$ to form a cycle $C$.
Here $C$ and $T$ cover $S$.

For each gap still without an assignment, let $C,T$ be as above
and $S'=V(C)\cup V(T)$. In both constructions $|S'|=c$ and
$U\subseteq S'$. Our next aim is to find a path $P'$ on $S'$ from
$b$ to a vertex $h$ of $T$ such that $d(h)\ge m$ and the vertex
just before $h$ lies in $H$. If every vertex of $T$ has degree at
least $m$, delete $bv$ from $C$ and append $T$ at $v$. This works
because $v\in U\subseteq H$ and all labels on $T$ exceed $a$.

Suppose then that some $u\in V(T)$ has $d(u)<m$. Since $u$ lies
in the gap, it is nonadjacent to $b$. Also
$\lambda(u)>a>d(b)$ and $\lambda(u)+a\ge c$. If $d(u)<\lambda(u)$,
then \eqref{B} would imply $d(u)\ge m$. Hence
\[
             d(b)<a<\lambda(u)\le d(u)<m=c-d(b).
\]
It follows that $2d(b)<c$ and $b\in B$. The same argument shows
that every vertex of $T$ is high, since its degree is at least
$m>q$ or at least its label.

Keeping $S'$ and $bv$ fixed, consider all ways to partition $S'$
into a cycle containing $bv$ and a nonempty path whose first vertex
is adjacent to $v$. Require the path to use only vertices of the
original $T$. Choose such a partition with the fewest vertices on
the path and retain the notation $C,T$. Among the orderings
$T=t_1\ldots t_j$ with $vt_1\in E(G)$ on this vertex set, choose
one for which $h=t_j$ has largest label. By rotating the path $vT$
at $h$, we obtain $d_{vT}(h)$ distinct possible last vertices in
$T$, including $h$. Their labels all exceed $a$ and are at most
$\lambda(h)$. Thus
\begin{equation}\label{tail}
                      \lambda(h)\ge a+d_{vT}(h).
\end{equation}

Orient $C-bv$ from $b$ to $v$. For $p\ne v$ on $C$, let $p^+$
denote its successor in this direction. Let
$Z=\{p^+:p\in N_C(h)\setminus\{v\}\}$. For each $p^+\in Z$,
the path $b\overrightarrow C p\,h\overleftarrow T t_1\,v
\overleftarrow C p^+$ covers $S'$. Hence $p^+$ is nonadjacent to
$b$, and in particular $p^+\ne v$. Also $p^+$ has no neighbour
on $T$. Indeed, if $p^+t_i\in E(G)$, replacing $pp^+$ in $C$ by
$p\,h\overleftarrow T t_i\,p^+$ preserves $bv$. For $i=1$ we get
a cycle of length $c$, and for $i>1$ the remaining path
$t_1\ldots t_{i-1}$ contradicts the choice of $T$.

Any two distinct vertices in $Z\cup\{h\}$ are the ends of a path
on $V(C)\cup\{h\}$ containing $bv$. For $h$ and $p^+$, delete
$pp^+$ and add $ph$. For two successors $p^+$ and $u^+$, delete
$pp^+$ and $uu^+$ and add $ph$ and $uh$. The deleted edges are
disjoint, since their heads are nonadjacent to $h$ and their tails
are adjacent to $h$. The two tails lie on different remaining
subpaths of $C$, so the new edges join them through $h$.

We use these paths twice. First, no two vertices of $Z\cup\{h\}$
have a common neighbour outside $S'$. Such a neighbour would close
their path to a cycle of length $c-j+2$ containing $bv$. If $j=1$,
this cycle is long. If $j\ge2$, delete $bv$ and append
$t_1\ldots t_{j-1}$ at $v$. The resulting path from $b$ has
$c+1$ vertices and ends at a high vertex, although every such end belongs
to $L_0$ and has degree at most $|L_0|<q$.

Second, at most one high vertex of $Z$ has no neighbour outside
$S'$. Suppose there are two, and orient the path just constructed
from one to the other. As neither end has a neighbour on $T$ or
outside $S'$, all their neighbours lie on this path. Of the $c-j$
directed path edges, at least $2(q+1)-(c-j)\ge j$ have both their
head adjacent to the first end and their tail adjacent to the last
end. Indeed, the two sets of edges have sizes equal to the two end
degrees. Removing any edge in their intersection and joining its
head and tail to the respective ends closes a cycle on all vertices
of the path. If $j=1$ the cycle has length $c$. If $j\ge2$,
we can avoid removing $bv$. The remaining path $t_1\ldots t_{j-1}$
then contradicts the minimality of $j$.

To bound $d(h)$, count all neighbours of $h$ outside $S'$, each
vertex of $Z$ of degree at most $q$, and one neighbour outside
$S'$ for each high vertex of $Z$ having such a neighbour. By the
first observation all counted vertices are distinct, and by the
second we have omitted at most one member of $Z$. Each counted
vertex outside $S'$ lies in $L_0$, since we can extend a path on
$S'$ from $b$ to $h$ or to a member of $Z$ by this vertex.
Thus all counted vertices have degree at most $q$ and are
nonadjacent to $b$. As $b\in B$ and $B$ is a clique, their labels
are at most $q$. Since $|Z|=|N_C(h)\setminus\{v\}|$, we have
\[
 \begin{aligned}
 d(h)&=d_{vT}(h)+|Z|+|N(h)\setminus S'|\\
     &\le d_{vT}(h)+q+1<a+d_{vT}(h)\le\lambda(h),
 \end{aligned}
\]
where the last two inequalities follow from (i) and \eqref{tail}.
Since $bh\notin E(G)$ and $\lambda(h)>a$, we obtain $d(h)\ge m$
by \eqref{B}. Delete $bv$ and append $T$ at $v$ to obtain $P'$.
The vertex just before $h$ is $v$ if $j=1$ and $t_{j-1}$ otherwise.
In both cases it lies in $H$.

We finally choose distinct vertices outside $S$ for all remaining
gaps. For the path $P'$ just obtained let $V=N(h)\setminus S'$. Since
$d(b)+d(h)\ge c$ and $U\subseteq S'$, \eqref{kop} implies that
$V\ne\varnothing$.
We claim that
\begin{equation}\label{contacts}
                   |N_{P'}(V)\setminus\{h\}|<|V|.
\end{equation}
In this paragraph take successors along $P'$ from $b$ to $h$.
For $u\in N_{P'}(V)\setminus\{h\}$ choose $w\in V$ adjacent to $u$.
If $u=h^-$, we can insert $w$ between $u$ and $h$ to obtain a
path from $b$ on $c+1$ vertices ending in $H$. Thus $u^+\ne h$. If $u^{++}$
belongs to $U$, the cycle
$b\overrightarrow{P'}u\,w\,h\overleftarrow{P'}u^{++}\,b$ has
length $c$. If $u^+$ is adjacent to $h$, then
$b\overrightarrow{P'}u\,w\,h\,u^+\overrightarrow{P'}h^-$ is a
path on $c+1$ vertices ending at $h^-\in H$. These contradictions
show that all the distinct successors $u^+$ avoid
$U^-\cup N_{P'}(h)\cup\{h\}$. The three sets are disjoint. Indeed,
if $p\in U^-\cap N_{P'}(h)$, then
$b\overrightarrow{P'}p\,h\overleftarrow{P'}p^+\,b$ is a cycle
on $S'$. Since $U\subseteq S'$ and $d(b)+d(h)\ge c$,
\[
 |N_{P'}(V)\setminus\{h\}|
 \le c-1-d(b)-d_{P'}(h)
 =c-1-d(b)-d(h)+|V|\le |V|-1 .
\]
This proves \eqref{contacts}.

Start with a matching between $S$ and $W$ consisting of all edges
$pw_p$ from (ii) with $p\in U$, including those for which $w_p$
was replaced by $p^+$, and all edges $pw_p$ already used for gaps.
These edges are disjoint by (ii). Process the remaining gaps one
at a time. At each step the matching has no end in the current gap.
In particular it does not meet $h$.

If $S'=S$, keep the matching for now. If
$S'=(S\setminus\{d\})\cup\{w_p\}$, then $d=p^+$ replaced $w_p$,
where $p\in U$. Temporarily replace $pw_p$ in the matching by $pd$.
Since $d$ lies in the current gap and $h\ne d$, we have in either
case a matching between $S'$ and $V(G)\setminus S'$ avoiding $h$.
If all members of $V$ were matched, their distinct partners would
belong to $N_{P'}(V)\setminus\{h\}$, contrary to \eqref{contacts}.
Choose an unmatched vertex $w\in V$. In the second case $d$ is
matched and $w_p\in S'$, so $w\in W$ and $w\ne w_p$. We may thus
restore $pw_p$ if necessary and add $hw$ to the matching.

Assign $w$ to the current gap. Extending $P'$ at $h$ to $w$ shows
that $w\in L_0$, so $\lambda(w)\le a$. On the path $P$, the vertex
$h$ belongs either to the final part of the gap after its last
label at most $a$, or to a gap in which all labels exceed $a$.
Consequently its successor on $P$ lies in $U$ or has label greater
than $a$. In both cases it belongs to $H$. By \eqref{succ}, $w$
is nonadjacent to $z$.

Each new matching edge $hw$ meets $S$ only in the current gap.
Thus the matching has no end in any gap left to be considered,
as required for the next step. After all gaps have been treated,
the matching ensures that the choices outside $S$ are distinct.
The choices inside the gaps avoid the earlier replacements and
lie outside $N[b]$. Together with the $d(b)-t+1$ assignments
kept or replaced earlier, the $t-1$ gaps therefore yield $d(b)$
distinct vertices of label at most $a$ outside $M\cap N(z)$.
By \eqref{overlap} and \eqref{small},
\[
 c\le d(b)+d(z)\le d(b)+|M\cap N(z)|+|L_0|
     \le a+|L_0|<c .
\]
This contradiction proves Theorem~\ref{main}. \hfill$\square$

\section{Concluding remarks}

The two bounds in Lemma~\ref{runs} involving $\beta$ can both hold
with equality. For integers $t\ge2$ and $s\ge1$, take $t+1$ disjoint
copies of $K_{s+1}$ and a disjoint copy of $K_t$. Join each vertex
of $K_t$ to all vertices in the other cliques. The resulting graph
is $2$-connected, since after one vertex is deleted at least one
vertex of $K_t$ remains. A cycle avoiding $K_t$ lies in one
copy of $K_{s+1}$. A cycle meeting $K_t$ can visit at most
$t$ other cliques, one between each pair of successive visits to
$K_t$. Conversely, we can traverse $t$ such cliques in full and
join them cyclically using the $t$ vertices of $K_t$. Thus the
circumference is $t(s+2)$.

Let $c=t(s+2)+1$. Traverse all $t+1$ cliques of order $s+1$ in a
path $P$, placing one vertex of $K_t$ between successive cliques.
Then $|P|=(t+1)(s+1)+t=c+s$. For the ends $y,w$ we have
$d_P(y)=d_P(w)=t+s$. The $s$ neighbours of $y$ in the first clique
and the first vertex of $K_t$ form one interval. Each of the other
$t-1$ vertices of $K_t$ forms a separate interval. In the ordered
list in Lemma~\ref{runs}, only successive vertices of $K_t$ form
counted pairs, so $\beta=t-1$. It follows that
\[
 2(t+s)=c-1-(\beta-1)s,\qquad
 2(t+s)+t=c+1-(\beta-1)(s-1).
\]
In particular, if $s=1$, then equality holds in \eqref{run} for
every $t\ge2$.

We end by noting why the weak inequality $d(u)\le\lambda(u)$ in
\eqref{B} is needed. For $k\ge2$, let $G=K_{k,k+1}$ and $c=2k+1$.
Label the larger part $1,\ldots,k+1$ and the smaller part
$k+2,\ldots,2k+1$. Two vertices in the smaller part have degree
sum $2k+2$. In the larger part, the only two labels with sum at
least $c$ are $k$ and $k+1$. Both vertices have degree $k$.
Thus, if $d(u)\le\lambda(u)$ were replaced by $d(u)<\lambda(u)$,
the graph would satisfy the modified condition. Yet every cycle
uses equally many vertices from the two parts, and alternating
between $k$ vertices of each part gives a cycle of length $2k$.
Hence $c(G)=2k<c$.

\section*{Declarations}

\noindent \textbf{Conflict~of~interest}:
The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\noindent \textbf{Data~availability}:
Data sharing is not applicable to this paper as no datasets were generated or analyzed during the current study.

\noindent \textbf{AI~usage}:
The authors used ChatGPT (OpenAI) to assist with language editing and the refinement of the presentation of the manuscript. The authors carefully reviewed and revised all AI-assisted text and take full responsibility for the content of the manuscript.

\end{document}